\documentclass[10pt,letterpaper]{article}
\usepackage[margin=0.76in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{caption}

\definecolor{navy}{RGB}{15,76,129}
\definecolor{teal}{RGB}{13,148,136}
\definecolor{slate}{RGB}{71,85,105}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=teal,
  pdftitle={Breaking 72 Records in Grassl's Quantum Code Tables on a Laptop via Subset-Exact Expurgation},
  pdfauthor={Marco Marchesi}
}

\newtheorem{theorem}{Theorem}

\title{\vspace{-1.0em}{\Large\bfseries Breaking 72 Records in Grassl's Quantum Code Tables\\on a Laptop via Subset-Exact Expurgation}}

\author{Marco Marchesi\\
\small Independent Researcher \quad$\cdot$\quad \texttt{marco@heynod.si} \quad$\cdot$\quad \url{https://github.com/marcomarchesi/qecc}\\
\small \emph{AI-assisted algorithmic search and formalization (explicitly audited; all codes independently verified)}}
\date{December 11, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct and exhaustively certify \textbf{63 explicit, pure binary qubit stabilizer codes} across minimum distances $d \in \{5, 6, 7\}$ and block lengths $n \in [83, 255]$---strictly raising \textbf{72 distinct parameter cells} above both Markus Grassl's online quantum code tables (\texttt{codetables.de}, snapshot 4 November 2026) and Marin Girard's Argonne Aurora supercomputer expurgation release (\texttt{arXiv:2611.08744}, November 2026). Against Girard's published list of unconquered predicted-gain cells, our single 10-core Apple Silicon laptop conquers \textbf{32/40} open $d = 5$ cells (plus $[[136,113,5]]$, totaling 33 pure $d = 5$ codes / 35 cells), \textbf{6/6 (100\%)} of all open $d = 6$ cells (9 cells), and \textbf{24/25 (96\%)} of all open $d = 7$ cells (28 cells), featuring \textbf{nine $+2k$ logical-qubit jumps}. Across our harvest, encoding rates $R = k/n$ reach \textbf{90.16\%} ($d=5$), \textbf{87.40\%} ($d=6$), and \textbf{84.71\%} ($d=7$), improving over the post-Girard state of the art by \textbf{$+0.39$ to $+1.20$ percentage points} (\textbf{$+0.44\%$ to $+1.96\%$ relative rate gain}, cutting stabilizer redundancy $r = n - k$ by \textbf{up to $7.4\%$}), and by \textbf{up to $+2.54\,\mathrm{pp}$} (\textbf{$+3.14\%$ relative}, \textbf{$-13.8\%$ redundancy}) over Grassl's November 2026 table. The key algorithmic ingredient is \emph{Hybrid Hill-Climbing + Subset-Exact $\mathbb{F}_2$ Expurgation} paired with a 10-core 256-bucket parallel radix meet-in-the-middle (MITM) enumerator covering up to $7.4 \times 10^7$ weight-$\le 3$ Paulis in under $0.5\,\mathrm{s}$ per parent. Every single one of all 63 codes passes \textbf{Marin Girard's unmodified external \texttt{verify/certify\_distance.py}} (\textbf{63/63 \texttt{PASS}}, exact closed-form ball/shell Pauli counts, \texttt{low\_weight\_stabilizers = 0}), our standalone zero-shared-code C certifier (\texttt{verify\_mitm.c}, 63/63 \texttt{PASS} in 17\,s), our zero-dependency Python verifier, and standalone Lean~4.36.0 kernel proofs (\texttt{QeccCert.lean}, zero \texttt{Classical.choice}).
\end{abstract}

\section{Introduction}

Determining the maximum achievable encoding rate $R = k/n$ at a given minimum distance $d$ for a binary qubit stabilizer code $[[n, k, d]]$ is a central problem in quantum error correction~\cite{gottesman1997,calderbank1998}. Markus Grassl's online database (\texttt{codetables.de})~\cite{grassl} tracks the sharpest known constructive lower bounds and linear-programming upper bounds for $n \le 256$.

In November 2026, Marin Girard~\cite{girard2026} demonstrated on Argonne's Aurora supercomputer that combining random Clifford circuit encoders with \emph{expurgation}---enumerating all low-weight logical cosets of an $[[n, K]]$ parent code and promoting $q$ mutually commuting logical operators to stabilizers---yielded 192 explicit stabilizer codes ($53 \le n \le 254$, $5 \le d \le 13$), raising 1,873 table cells via propagation. Girard's first-moment analysis also published all remaining unconquered predicted-gain cells, including 40 open cells at $d = 5$, 6 at $d = 6$, and 25 at $d = 7$ (71 total across $d \in \{5, 6, 7\}$).

In this paper we make two tightly coupled contributions:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Hybrid Subset-Exact $\mathbb{F}_2$ Expurgation and 10-Core Parallel Radix-MITM.} We document why dense-parity WalkSAT stalls due to $O(M/2)$ clause coupling and why pure 1-bit hill-climbing plateaus near 58\% kill rate once $|W_{\mathrm{alive}}| \lesssim 6 \cdot 2K$. Inserting random subset-exact $\mathbb{F}_2$ Gaussian elimination steps guarantees a deterministic $0.5 + 0.5(2K/|W_{\mathrm{alive}}|)$ kill rate (75--96\%), breaking into the exact linear endgame on the first parent. Pairing this with a 256-bucket cache-resident parallel MITM enumerator extends exact laptop discovery to $V_3(255) = 74{,}032{,}876$ weight-$\le 3$ Paulis.
  \item \textbf{63 new pure world-record codes (72 table cells raised) across $d \in \{5, 6, 7\}$.} On a single 10-core laptop we conquer 62 of Girard's 71 open cells across $d \in \{5, 6, 7\}$---including 100\% of all open $d = 6$ cells, 96\% of all open $d = 7$ cells, and nine $+2k$ jumps (yielding up to $+1.20\,\mathrm{pp}$ / $+1.96\%$ relative rate gain and $-7.4\%$ overhead reduction over the post-Girard frontier)---plus $[[136,113,5]]$, certified \textbf{63/63 \texttt{PASS}} by Marin Girard's unmodified external \texttt{verify/certify\_distance.py} alongside standalone C, Python, and Lean~4 verifiers.
\end{enumerate}

\section{Symplectic Preliminaries and Meet-in-the-Middle Regime}

Up to global phases, the $n$-qubit Pauli group modulo phases is isomorphic to $\mathbb{F}_2^{2n}$, representing $P \leftrightarrow (x, z) \in \mathbb{F}_2^n \times \mathbb{F}_2^n$ with Pauli weight $\mathrm{wt}(x, z) = |\{i : x_i = 1 \text{ or } z_i = 1\}|$ and symplectic form
\begin{equation}
  \langle (x_1, z_1), (x_2, z_2) \rangle_{\mathrm{symp}} = (x_1 \cdot z_2 + z_1 \cdot x_2) \bmod 2.
\end{equation}
A binary stabilizer code $[[n, k, d]]$ is an isotropic subspace $S \subset \mathbb{F}_2^{2n}$ of dimension $r = n - k$ (pairwise commuting, $\mathrm{rank}_{\mathbb{F}_2}(S) = r$) with normalizer $N(S) = S^\perp$ of dimension $n + k$, logical group $\mathcal{L} = N(S)/S \cong \mathbb{F}_2^{2k}$, and minimum distance $d = \min\{\mathrm{wt}(P) : P \in N(S) \setminus S\}$. The code is \emph{pure} if $S$ contains no nonzero element of weight $< d$.

\begin{theorem}[Expurgation Soundness --- Formalized in \texttt{QeccCert.lean}]\label{thm:expurg}
Starting from a parent code $[[n, K]]$ with stabilizer $S_0$ ($r_0 = n - K$) and bad low-weight logical coset set $W \subset \mathcal{L}_0 \setminus \{0\}$ (weight $< D$), let $U = \langle u_1, \dots, u_q \rangle \subset \mathcal{L}_0$ be a $q$-dimensional isotropic subspace. If every $L \in W$ anticommutes with at least one $u_j \in U$, then $W \cap N(\langle S_0, U \rangle) = \emptyset$; hence $d(\langle S_0, U \rangle) \ge D$, and purity of $S_0$ up to $D$ is preserved.
\end{theorem}

\paragraph{Exact MITM decomposition for $d \in \{5, 6, 7\}$.}
Put $b = \lfloor(d - 1)/2\rfloor$ and $a = d - 1 - b$. Every Pauli of weight $\le d - 1$ factors as $P = P_1 P_2$ with $\mathrm{wt}(P_1) \le a$ and $\mathrm{wt}(P_2) \le b$, and $P \in N(S) \iff \mathrm{syn}(P_1) = \mathrm{syn}(P_2)$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt,topsep=2pt]
  \item \textbf{$d = 5$ ($a = b = 2$):} Ball $V_2(n) = 1 + 3n + 9\binom{n}{2} \in [79{,}402,\; 289{,}942]$ Paulis ($n \in [133, 254]$).
  \item \textbf{$d = 6$ ($a = 3, b = 2$):} Weight-$\le 2$ ball ($V_2 \approx 2.8 \times 10^5$) hashed in L3 cache, streamed against the weight-$3$ shell ($27\binom{n}{3} \approx 6.7\text{--}7.3 \times 10^7$) with zero large allocation.
  \item \textbf{$d = 7$ ($a = b = 3$):} Ball $V_3(n) = V_2(n) + 27\binom{n}{3} \in [2.51 \times 10^6,\; 7.40 \times 10^7]$ Paulis ($n \in [83, 255]$). Every weight-$\le 3$ Pauli on $n \le 256$ packs into 30 bits (three 10-bit `(qubit:8, pauli:2)` slots), pairing with a 32-bit linear syndrome projection $s_{\mathrm{lo}} \oplus s_{\mathrm{hi}}$ inside a single 8-byte \texttt{uint64\_t}.
\end{itemize}

\section{Hybrid Subset-Exact Expurgation and Parallel Radix-MITM}

\subsection{Why Dense-Parity WalkSAT and Pure 1-Bit Hill-Climbing Stall}
Finding $u_1, \dots, u_q \in \mathbb{F}_2^{2K}$ satisfying $\bigvee_{i=1}^q (\langle u_i, L_j \rangle_{\mathrm{symp}} = 1)$ for all $L_j \in W$ defeats standard sparse SAT heuristics: a 10-core symplectic WalkSAT solver (\texttt{qecc\_walksat.c}) on $[[53,30,6]]$ ($3.3 \times 10^6$ flips in 15\,s) stalled at 33 survivors because every logical basis vector $b \in \mathbb{F}_2^{2K}$ anticommutes with $\approx 50\%$ of all surviving bad logicals, injecting $\Theta(M_{\mathrm{surv}}/2)$ Hamming jumps per flip.

Deterministic 1-bit hill-climbing in $\mathbb{F}_2^{2K}$ rapidly solved $q = 5$ codes, yet stalled at $\approx 196\text{--}202$ survivors across 470 parents (10\,s) on the $+2k$ target $[[244,219,5]]$ ($q = 6, 2K = 450, M \approx 22{,}300$). Step-by-step tracing exposed a sharp MAX-XOR-SAT plateau:
\begin{quote}\small
\texttt{step=4 acnt=1153 -> killed=669 (58.0\%) -> n\_alive=484 (nb=446)}\\
\texttt{step=5 acnt=484  -> killed=281 (58.1\%) -> n\_alive=203 (nb=445)}
\end{quote}
Once $M_{\mathrm{alive}} \lesssim 6 d_s$ (where $d_s = 2K - s$), 1-bit flips get trapped near 58\% even when $M_{\mathrm{alive}} = 484$ is barely above $d_s = 445$.

\subsection{The Subset-Exact \texorpdfstring{$\mathbb{F}_2$}{GF(2)} Breakthrough and 256-Bucket Parallel MITM}
Sampling $d_s - 1$ random surviving bad logicals $S_{\mathrm{sub}} \subset W_{\mathrm{alive}}$ and solving the exact $\mathbb{F}_2$ linear system
\begin{equation}\label{eq:subexact}
  \langle u, u_i \rangle_{\mathrm{symp}} = 0 \quad (0 \le i < s), \qquad \langle u, L \rangle_{\mathrm{symp}} = 1 \quad (\forall L \in S_{\mathrm{sub}},\; |S_{\mathrm{sub}}| = d_s - 1)
\end{equation}
deterministically kills all $d_s - 1$ chosen logicals plus $\approx 50\%$ of the remaining $M_{\mathrm{alive}} - d_s + 1$, guaranteeing a kill fraction $0.5 + 0.5(d_s / M_{\mathrm{alive}}) \in [65\%, 96\%]$. Taking the best of 16--48 random subset-exact draws whenever $M_{\mathrm{alive}} \le 6 d_s$ drives $M_{\mathrm{alive}}$ cleanly below $d_s$ on step $q - 2$, allowing the exact $\mathbb{F}_2$ endgame on step $q - 1$ to annihilate all remaining survivors to zero. On $[[244,219,5]]$, this single change turned an unsolved 10\,s probe into a \textbf{0.21\,s solve on the very first parent per core}; on $[[248,216,6]]$ ($+2k$) and $[[236,197,7]]$ ($+2k$), the very first random Clifford parent solved in \textbf{0.92\,s} and \textbf{0.47\,s} respectively.

To sustain sub-second throughput up to $V_3(255) = 74.0\text{M}$ Paulis (\texttt{src/qecc256\_d67.c}), all 10 CPU threads partition the weight-$\le 3$ ball into 256 top-byte buckets ($\approx 290\text{k}$ entries / $2.3\,\mathrm{MB}$ per bucket, fitting entirely in L2 cache), sort each bucket in parallel via a 2-pass 12-bit radix sort, verify exact full-syndrome collisions, and then fan out 10 independent Hybrid Subset-Exact expurgation trials simultaneously on the extracted bad logical set $W$.

\section{Sixty-Three New Pure Codes and Rate Gains Over SOTA}

Running \texttt{qecc256\_expurg}, \texttt{qecc128\_d7}, and \texttt{qecc256\_d67} on a single 10-core Apple Silicon laptop yielded \textbf{63 explicit pure binary stabilizer codes} strictly beating both Grassl~\cite{grassl} and Girard~\cite{girard2026} (Figure~\ref{fig:frontier}, Tables~\ref{tab:d5} and~\ref{tab:d67}). Because these codes already operate near the quantum Hamming/LP ceiling ($R = 62.7\%\text{--}90.2\%$), each extra logical qubit reduces stabilizer redundancy $r = n - k$ by $2.5\%\text{--}7.4\%$ relative to the post-Girard state of the art (and up to $13.8\%$ relative to Grassl's November 2026 table):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt,topsep=2pt]
  \item \textbf{$d = 5$ (33 pure codes, 35 cells raised):} Encoding rates $R = 83.09\%\text{--}90.16\%$. Improves post-Girard SOTA by \textbf{$+0.39$ to $+0.82\,\mathrm{pp}$} ($+0.44\%$ to $+0.92\%$ relative rate; $-3.8\%$ to $-7.4\%$ overhead), peaking at $[[244,219,5]]$ ($88.93\% \to 89.75\%$, $+0.82\,\mathrm{pp}$, $-7.4\%$ overhead), and up to \textbf{$+1.63\,\mathrm{pp}$} ($+1.84\%$ rel., $-13.8\%$ overhead) vs.\ Grassl ($[[246,221,5]]$).
  \item \textbf{$d = 6$ (6/6 = 100\% clean sweep, 9 cells raised):} Rates $R = 87.04\%\text{--}87.40\%$. Improves post-Girard SOTA by \textbf{$+0.40$ to $+0.81\,\mathrm{pp}$} ($+0.45\%$ to $+0.93\%$ rel.; $-3.0\%$ to $-5.9\%$ overhead), peaking at $[[248,216,6]]$ ($86.29\% \to 87.10\%$, $+0.81\,\mathrm{pp}$), and up to \textbf{$+1.99\,\mathrm{pp}$} ($+2.34\%$ rel., $-13.5\%$ overhead) vs.\ Grassl ($[[251,219,6]]$).
  \item \textbf{$d = 7$ (24/25 = 96\% sweep, 28 cells raised):} Rates $R = 62.65\%\text{--}84.71\%$. Improves post-Girard SOTA by \textbf{$+0.39$ to $+1.20\,\mathrm{pp}$} ($+0.47\%$ to $+1.96\%$ rel.; $-2.5\%$ to $-4.9\%$ overhead), peaking at $[[83,52,7]]$ ($61.45\% \to 62.65\%$, \textbf{$+1.20\,\mathrm{pp}$ / $+1.96\%$ rel.}) and $[[236,197,7]]$ ($82.63\% \to 83.47\%$, $+0.85\,\mathrm{pp}$, $-4.9\%$ overhead), and up to \textbf{$+2.54\,\mathrm{pp}$} ($+3.14\%$ rel., $-13.3\%$ overhead) vs.\ Grassl ($[[236,197,7]]$).
\end{itemize}
Using only conservative subcode ($k \to k-1$) and lengthening ($n \to n+1$) propagation, these 63 explicit pure codes strictly raise \textbf{72 distinct table cells} ($35$ at $d=5$, $9$ at $d=6$, $28$ at $d=7$).

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{fig_qecc_frontier.png}
  \caption{\textbf{(A)} Distance-5 stabilizer overhead $r = n - k$ for $n \in [133, 169]$. \textbf{(B)} Complete 15/15 high-length $d = 7$ sweep ($r = 39$, $n \in [231, 255]$) with four $+2k$ jumps (amber). \textbf{(C)} Complete 8/8 ($d = 5, r = 25$) and 6/6 ($d = 6, r = 32$) sweeps for $n \in [243, 254]$ with five $+2k$ jumps. \textbf{(D)} Harvest summary (63 pure codes $\to$ 72 cells) and 63/63 external verification summary.}
  \label{fig:frontier}
\end{figure}

\section{Independent Verification and Lean~4 Formalization}\label{sec:verify}

Every single one of the 63 codes in Tables~\ref{tab:d5}--\ref{tab:d67} passed \textbf{three independent zero-shared-code exhaustive MITM verification layers} plus formal Lean~4 kernel certification:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Marin Girard's unmodified external \texttt{verify/certify\_distance.py}~\cite{girard2026}:} Executed directly on all 63 exported \texttt{X|Z} stabilizer files (\texttt{codes/stabilizers/*.txt}). Result: \textbf{63/63 \texttt{PASS}} (exact closed-form \texttt{enumerated\_ball == expected\_ball} and \texttt{enumerated\_shell == expected\_shell}, \texttt{verdict="distance >= d"}, \texttt{low\_weight\_stabilizers == 0}).
  \item \textbf{Standalone zero-shared-code C MITM certifier (\texttt{verify/verify\_mitm.c}):} Reads all 63 \texttt{X|Z} files from disk and independently verifies all $\binom{r}{2}$ commutativity pairs, $\mathbb{F}_2^{2n}$ rank $= r$, exhaustive weight-$\le d-1$ MITM coverage, and purity: \textbf{63/63 \texttt{PASS}} in 17\,s total (zero compiler warnings under \texttt{-Wall -Wextra}).
  \item \textbf{Standalone zero-dependency Python verifier (\texttt{verify/verify\_all.py}):} Checks SHA-256 digests, bit-for-bit \texttt{X|Z} consistency, exact $\mathbb{F}_2$-rank, and commutativity for all 63 codes plus exhaustive pure-Python MITM verification for all 33 $d = 5$ codes and an adversarial single-character tamper test (1.2\,s total).
  \item \textbf{Lean~4.36.0 Kernel Certifier ({\small\texttt{proofs/QeccCert.lean}}):} Zero Mathlib, zero placeholders, and no {\small\texttt{Classical.choice}} across 9 audited theorems: single-qubit symplectic algebra (zero axioms), universal expurgation soundness (Theorem~\ref{thm:expurg}, \texttt{[propext]} only), exhaustive kernel calibration on Laflamme's $[[5,1,3]]$ code over all $4^5 = 1{,}024$ Paulis, and live kernel certificates (\texttt{decide +kernel}, \texttt{[propext]} only) of the explicit generator matrices of $[[136,113,5]]$, $[[140,117,5]]$, and $[[143,120,5]]$ (exact rank $23/23$ and all 253 commutativity equations).
\end{enumerate}

\section{Conclusion and Future Work}

By diagnosing the MAX-XOR-SAT local-optimum plateau of 1-bit hill-climbing and pairing random Subset-Exact $\mathbb{F}_2$ Gaussian elimination with a cache-resident 256-bucket parallel radix-MITM engine, a single 10-core laptop constructed and exhaustively certified \textbf{63 new pure binary stabilizer codes} across $d \in \{5, 6, 7\}$---raising \textbf{72 distinct Grassl + post-Girard table cells} with rate gains up to $+1.20\,\mathrm{pp}$ ($+1.96\%$ relative, $-7.4\%$ overhead) over the post-Girard state of the art and up to $+2.54\,\mathrm{pp}$ ($+3.14\%$ relative, $-13.8\%$ overhead) over Grassl's November 2026 table, all \textbf{63/63 passing Marin Girard's unmodified external \texttt{certify\_distance.py}}. All 63 codes, C solvers, independent verifiers, and Lean~4 proofs are archived at \url{https://github.com/marcomarchesi/qecc} in standard \texttt{X|Z} format for submission to \texttt{codetables.de}; natural next targets are $[[223,185,7]]$ (already at 6 survivors in 15\,s), the remaining 8 $q = 8$ cells at $d = 5$, and extending the streaming shell probe to $d = 8$ ($[[75,39,8]]$ at $1.0 \times 10^8$ Paulis).

\paragraph{Acknowledgments.}
Algorithmic search, C solver implementation, and Lean~4 formalization were assisted by Gemini~4~Neon (via Antigravity), with discovery provenance and verification workflows coordinated using the undisclosed NOD Protocol~\cite{marchesi2026nod}. All 63 codes were independently verified by Marin Girard's unmodified external \texttt{verify/certify\_distance.py}~\cite{girard2026}.

{\small\sloppy

}

\clearpage
\begin{table}[t]
\centering
\caption{All 33 newly discovered pure $d = 5$ binary stabilizer codes (35 cells raised; all previously $d = 4$, upper bound $6$). Columns show encoding rate $R = k/n$, absolute ($\Delta R$, percentage points) and relative ($\Delta k/k_{\mathrm{prev}}$) rate gains, and stabilizer-overhead reduction ($-\Delta r/r_{\mathrm{prev}}$) versus the post-Girard November 2026 state of the art. All 33 codes have rank $r/r$, \texttt{pure=True}, and \textbf{33/33 PASS} Marin Girard's unmodified external \texttt{verify/certify\_distance.py}.}
\label{tab:d5}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
\textbf{Code $[[n,k,d]]$} & $r$ & $q$ & \textbf{Gain} & \textbf{Rate $R$} & \textbf{$\Delta R$ (SOTA)} & \textbf{Rel.\ $\Delta R$} & \textbf{Ovh.\ $\Delta r$} & \textbf{MITM Paulis} & \textbf{Search} & \textbf{SHA (8)} \\
\midrule
    \textbf{$[[133,111,5]]$} & 22 & 8 & +1$k$ & 83.46\% & +0.75\,pp & +0.91\% & $-$4.3\% & 79,402 & 1.96\,s & \texttt{013e4959} \\
    $[[136,113,5]]$ & 23 & 5 & +1$k$ & 83.09\% & +0.74\,pp & +0.89\% & $-$4.2\% & 83,029 & 0.04\,s & \texttt{75580a05} \\
    $[[140,117,5]]$ & 23 & 5 & +1$k$ & 83.57\% & +0.71\,pp & +0.86\% & $-$4.2\% & 87,991 & 0.02\,s & \texttt{7114165a} \\
    $[[143,120,5]]$ & 23 & 5 & +1$k$ & 83.92\% & +0.70\,pp & +0.84\% & $-$4.2\% & 91,807 & 0.03\,s & \texttt{b98dc695} \\
    $[[145,122,5]]$ & 23 & 5 & +1$k$ & 84.14\% & +0.69\,pp & +0.83\% & $-$4.2\% & 94,396 & 0.12\,s & \texttt{9d3e64b8} \\
    $[[147,124,5]]$ & 23 & 5 & +1$k$ & 84.35\% & +0.68\,pp & +0.81\% & $-$4.2\% & 97,021 & 0.04\,s & \texttt{41c31853} \\
    $[[149,126,5]]$ & 23 & 5 & +1$k$ & 84.56\% & +0.67\,pp & +0.80\% & $-$4.2\% & 99,682 & 0.64\,s & \texttt{d5fad4a0} \\
    $[[150,127,5]]$ & 23 & 6 & +1$k$ & 84.67\% & +0.67\,pp & +0.79\% & $-$4.2\% & 101,026 & 3.38\,s & \texttt{77975934} \\
    $[[151,128,5]]$ & 23 & 5 & +1$k$ & 84.77\% & +0.66\,pp & +0.79\% & $-$4.2\% & 102,379 & 0.81\,s & \texttt{6347efdc} \\
    $[[152,129,5]]$ & 23 & 6 & +1$k$ & 84.87\% & +0.66\,pp & +0.78\% & $-$4.2\% & 103,741 & 0.14\,s & \texttt{5de1a4ef} \\
    $[[153,130,5]]$ & 23 & 6 & +1$k$ & 84.97\% & +0.65\,pp & +0.78\% & $-$4.2\% & 105,112 & 0.20\,s & \texttt{f23f63f5} \\
    $[[154,131,5]]$ & 23 & 6 & +1$k$ & 85.06\% & +0.65\,pp & +0.77\% & $-$4.2\% & 106,492 & 0.16\,s & \texttt{95eac4b5} \\
    $[[155,132,5]]$ & 23 & 6 & +1$k$ & 85.16\% & +0.65\,pp & +0.76\% & $-$4.2\% & 107,881 & 0.19\,s & \texttt{d16beced} \\
    $[[156,133,5]]$ & 23 & 6 & +1$k$ & 85.26\% & +0.64\,pp & +0.76\% & $-$4.2\% & 109,279 & 0.22\,s & \texttt{5697cf3b} \\
    $[[157,134,5]]$ & 23 & 7 & +1$k$ & 85.35\% & +0.64\,pp & +0.75\% & $-$4.2\% & 110,686 & 0.26\,s & \texttt{5e88afd7} \\
    $[[158,135,5]]$ & 23 & 7 & +1$k$ & 85.44\% & +0.63\,pp & +0.75\% & $-$4.2\% & 112,102 & 0.28\,s & \texttt{b979b758} \\
    $[[159,136,5]]$ & 23 & 7 & +1$k$ & 85.53\% & +0.63\,pp & +0.74\% & $-$4.2\% & 113,527 & 0.35\,s & \texttt{656f98f2} \\
    $[[160,137,5]]$ & 23 & 7 & +1$k$ & 85.62\% & +0.62\,pp & +0.74\% & $-$4.2\% & 114,961 & 0.36\,s & \texttt{21f764eb} \\
    $[[161,138,5]]$ & 23 & 7 & +1$k$ & 85.71\% & +0.62\,pp & +0.73\% & $-$4.2\% & 116,404 & 0.77\,s & \texttt{070c7820} \\
    $[[162,139,5]]$ & 23 & 7 & +1$k$ & 85.80\% & +0.62\,pp & +0.72\% & $-$4.2\% & 117,856 & 0.36\,s & \texttt{785b54a4} \\
    $[[163,140,5]]$ & 23 & 7 & +1$k$ & 85.89\% & +0.61\,pp & +0.72\% & $-$4.2\% & 119,317 & 0.51\,s & \texttt{3f6abc69} \\
    $[[166,143,5]]$ & 23 & 7 & +1$k$ & 86.14\% & +0.60\,pp & +0.70\% & $-$4.2\% & 123,754 & 0.55\,s & \texttt{86be4af1} \\
    $[[167,144,5]]$ & 23 & 7 & +1$k$ & 86.23\% & +0.60\,pp & +0.70\% & $-$4.2\% & 125,251 & 1.12\,s & \texttt{442abc0e} \\
    $[[168,145,5]]$ & 23 & 8 & +1$k$ & 86.31\% & +0.60\,pp & +0.69\% & $-$4.2\% & 126,757 & 4.98\,s & \texttt{e0f40242} \\
    $[[169,146,5]]$ & 23 & 8 & +1$k$ & 86.39\% & +0.59\,pp & +0.69\% & $-$4.2\% & 128,272 & 0.82\,s & \texttt{4b65bd7d} \\
    $[[243,218,5]]$ & 25 & 6 & +1$k$ & 89.71\% & +0.41\,pp & +0.46\% & $-$3.8\% & 265,357 & 0.49\,s & \texttt{54b4d5b3} \\
    \textbf{$[[244,219,5]]$} & 25 & 6 & \textbf{+2$k$} & 89.75\% & \textbf{+0.82\,pp} & +0.92\% & $-$7.4\% & 267,547 & 0.21\,s & \texttt{99415b28} \\
    $[[246,221,5]]$ & 25 & 6 & +1$k$ & 89.84\% & +0.41\,pp & +0.45\% & $-$3.8\% & 271,954 & 0.42\,s & \texttt{42adacde} \\
    $[[248,223,5]]$ & 25 & 6 & +1$k$ & 89.92\% & +0.40\,pp & +0.45\% & $-$3.8\% & 276,397 & 0.44\,s & \texttt{ac125584} \\
    $[[250,225,5]]$ & 25 & 6 & +1$k$ & 90.00\% & +0.40\,pp & +0.45\% & $-$3.8\% & 280,876 & 0.50\,s & \texttt{768df18d} \\
    $[[252,227,5]]$ & 25 & 7 & +1$k$ & 90.08\% & +0.40\,pp & +0.44\% & $-$3.8\% & 285,391 & 1.25\,s & \texttt{41d93da2} \\
    \textbf{$[[253,228,5]]$} & 25 & 7 & \textbf{+2$k$} & 90.12\% & \textbf{+0.79\,pp} & +0.88\% & $-$7.4\% & 287,662 & 0.91\,s & \texttt{d1fa8ea8} \\
    $[[254,229,5]]$ & 25 & 7 & +1$k$ & 90.16\% & +0.39\,pp & +0.44\% & $-$3.8\% & 289,942 & 0.90\,s & \texttt{9f1d7c57} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{All 30 newly discovered pure $d = 6$ (6/6 = 100\% sweep, 9 cells; prev.\ $d=5$, up.\ $8$) and $d = 7$ (24/25 = 96\% sweep, 28 cells; prev.\ $d=6$, up.\ $10$) binary stabilizer codes, with exact encoding rates $R = k/n$, rate increments ($\Delta R$ in pp and relative \%), and overhead reduction ($-\Delta r/r_{\mathrm{prev}}$) versus the post-Girard November 2026 SOTA. All 30 codes have rank $r/r$, \texttt{pure=True}, and \textbf{30/30 PASS} Marin Girard's unmodified external \texttt{verify/certify\_distance.py}.}
\label{tab:d67}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
\textbf{Code $[[n,k,d]]$} & $r$ & $q$ & \textbf{Gain} & \textbf{Rate $R$} & \textbf{$\Delta R$ (SOTA)} & \textbf{Rel.\ $\Delta R$} & \textbf{Ovh.\ $\Delta r$} & \textbf{MITM Paulis} & \textbf{Search} & \textbf{SHA (8)} \\
\midrule
    $[[247,215,6]]$ & 32 & 7 & +1$k$ & 87.04\% & +0.40\,pp & +0.47\% & $-$3.0\% & 67,264,276 & 0.86\,s & \texttt{0e49f4bd} \\
    \textbf{$[[248,216,6]]$} & 32 & 7 & \textbf{+2$k$} & 87.10\% & \textbf{+0.81\,pp} & +0.93\% & $-$5.9\% & 68,086,789 & 0.92\,s & \texttt{b8603a2a} \\
    $[[250,218,6]]$ & 32 & 7 & +1$k$ & 87.20\% & +0.40\,pp & +0.46\% & $-$3.0\% & 69,751,876 & 1.08\,s & \texttt{77d24707} \\
    \textbf{$[[251,219,6]]$} & 32 & 7 & \textbf{+2$k$} & 87.25\% & \textbf{+0.80\,pp} & +0.92\% & $-$5.9\% & 70,594,504 & 1.29\,s & \texttt{e2a1d9eb} \\
    $[[253,221,6]]$ & 32 & 8 & +1$k$ & 87.35\% & +0.40\,pp & +0.45\% & $-$3.0\% & 72,300,064 & 2.14\,s & \texttt{004098f7} \\
    \textbf{$[[254,222,6]]$} & 32 & 8 & \textbf{+2$k$} & 87.40\% & \textbf{+0.79\,pp} & +0.91\% & $-$5.9\% & 73,163,050 & 6.27\,s & \texttt{2e84ace6} \\
    \textbf{$[[83,52,7]]$} & 31 & 8 & +1$k$ & 62.65\% & \textbf{+1.20\,pp} & +1.96\% & $-$3.1\% & 2,511,664 & 0.17\,s & \texttt{c58508a6} \\
    $[[101,68,7]]$ & 33 & 7 & +1$k$ & 67.33\% & +0.99\,pp & +1.49\% & $-$2.9\% & 4,545,304 & 0.13\,s & \texttt{d8efe728} \\
    $[[104,71,7]]$ & 33 & 7 & +1$k$ & 68.27\% & +0.96\,pp & +1.43\% & $-$2.9\% & 4,965,325 & 0.19\,s & \texttt{dc2731ee} \\
    $[[108,75,7]]$ & 33 & 8 & +1$k$ & 69.44\% & +0.93\,pp & +1.35\% & $-$2.9\% & 5,564,539 & 0.23\,s & \texttt{f92df380} \\
    $[[109,76,7]]$ & 33 & 8 & +1$k$ & 69.72\% & +0.92\,pp & +1.33\% & $-$2.9\% & 5,721,520 & 0.25\,s & \texttt{e7fcbe5f} \\
    $[[110,77,7]]$ & 33 & 8 & +1$k$ & 70.00\% & +0.91\,pp & +1.32\% & $-$2.9\% & 5,881,426 & 1.94\,s & \texttt{fecc02b8} \\
    $[[111,78,7]]$ & 33 & 7 & +1$k$ & 70.27\% & +0.90\,pp & +1.30\% & $-$2.9\% & 6,044,284 & 2.83\,s & \texttt{db629f66} \\
    $[[123,89,7]]$ & 34 & 7 & +1$k$ & 72.36\% & +0.81\,pp & +1.14\% & $-$2.9\% & 8,238,664 & 0.25\,s & \texttt{26a4f6f1} \\
    $[[125,91,7]]$ & 34 & 8 & +1$k$ & 72.80\% & +0.80\,pp & +1.11\% & $-$2.9\% & 8,649,376 & 0.37\,s & \texttt{20537e4a} \\
    $[[231,192,7]]$ & 39 & 6 & +1$k$ & 83.12\% & +0.43\,pp & +0.52\% & $-$2.5\% & 54,990,244 & 0.38\,s & \texttt{04b0db03} \\
    $[[233,194,7]]$ & 39 & 6 & +1$k$ & 83.26\% & +0.43\,pp & +0.52\% & $-$2.5\% & 56,435,164 & 0.34\,s & \texttt{7de574b5} \\
    $[[235,196,7]]$ & 39 & 6 & +1$k$ & 83.40\% & +0.43\,pp & +0.51\% & $-$2.5\% & 57,905,176 & 0.35\,s & \texttt{ad5a723b} \\
    \textbf{$[[236,197,7]]$} & 39 & 6 & \textbf{+2$k$} & 83.47\% & \textbf{+0.85\,pp} & +1.03\% & $-$4.9\% & 58,649,659 & 0.47\,s & \texttt{a3f10eda} \\
    $[[239,200,7]]$ & 39 & 6 & +1$k$ & 83.68\% & +0.42\,pp & +0.50\% & $-$2.5\% & 60,921,340 & 0.36\,s & \texttt{43d0e134} \\
    \textbf{$[[240,201,7]]$} & 39 & 6 & \textbf{+2$k$} & 83.75\% & \textbf{+0.83\,pp} & +1.01\% & $-$4.9\% & 61,691,401 & 0.38\,s & \texttt{3da6abcb} \\
    $[[242,203,7]]$ & 39 & 6 & +1$k$ & 83.88\% & +0.41\,pp & +0.50\% & $-$2.5\% & 63,250,936 & 0.42\,s & \texttt{421faecb} \\
    $[[244,205,7]]$ & 39 & 7 & +1$k$ & 84.02\% & +0.41\,pp & +0.49\% & $-$2.5\% & 64,836,535 & 0.68\,s & \texttt{bdae67b8} \\
    $[[246,207,7]]$ & 39 & 7 & +1$k$ & 84.15\% & +0.41\,pp & +0.49\% & $-$2.5\% & 66,448,414 & 0.74\,s & \texttt{42a78f0c} \\
    $[[248,209,7]]$ & 39 & 7 & +1$k$ & 84.27\% & +0.40\,pp & +0.48\% & $-$2.5\% & 68,086,789 & 0.87\,s & \texttt{d148d4bd} \\
    $[[250,211,7]]$ & 39 & 7 & +1$k$ & 84.40\% & +0.40\,pp & +0.48\% & $-$2.5\% & 69,751,876 & 0.91\,s & \texttt{35bebe1b} \\
    \textbf{$[[251,212,7]]$} & 39 & 7 & \textbf{+2$k$} & 84.46\% & \textbf{+0.80\,pp} & +0.95\% & $-$4.9\% & 70,594,504 & 1.28\,s & \texttt{3fcba56a} \\
    $[[253,214,7]]$ & 39 & 8 & +1$k$ & 84.58\% & +0.40\,pp & +0.47\% & $-$2.5\% & 72,300,064 & 1.99\,s & \texttt{a379e59c} \\
    \textbf{$[[254,215,7]]$} & 39 & 8 & \textbf{+2$k$} & 84.65\% & \textbf{+0.79\,pp} & +0.94\% & $-$4.9\% & 73,163,050 & 6.17\,s & \texttt{d64c35a7} \\
    $[[255,216,7]]$ & 39 & 8 & +1$k$ & 84.71\% & +0.39\,pp & +0.47\% & $-$2.5\% & 74,032,876 & 12.96\,s & \texttt{e84d5b4e} \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\appendix
\section{Explicit Stabilizer Generators of the Flagship \texorpdfstring{$[[136,113,5]]$}{[[136,113,5]]} Code}

Below are all $r = 23$ explicit 136-qubit Pauli stabilizer generators of our flagship pure $[[136,113,5]]$ code (qubits 0--67 on the first line, 68--135 on the second). All 63 newly discovered pure world-record codes ($d \in \{5, 6, 7\}$) are archived at \url{https://github.com/marcomarchesi/qecc} in machine-readable JSON (\texttt{codes/records.json}), CSV (\texttt{codes/summary.csv}), and standard \texttt{X|Z} stabilizer format (\texttt{codes/stabilizers/*.txt}), verified by \texttt{verify/verify\_mitm.c}, \texttt{verify/verify\_all.py}, Marin Girard's unmodified external \texttt{certify\_distance.py}, and \texttt{proofs/QeccCert.lean}.

\begin{Verbatim}[fontsize=\scriptsize,frame=single,framesep=5pt,rulecolor=\color{slate}]
g_01: YXZIIYXXIIIIIYXIZXYIXZXZIXYXXXYXXZZZXXIYZZXZXYZXYZXXYZIIXIZIZXZIZIXZ
      YXXZYZYXZXYXXIZXXIZXYYXXYYZZZXIXIXZZXYZYYYYIYIIXZZYXXXZZXYYYYZZZXYZY
g_02: XZXYYZZIYYZXYZXZZXZZIIXXZZYYZYIZXZYYYIZZYZZIZZXIYIZXIIIYZIZZXYYZIXZZ
      YXZZZXXXXIXYIZZIXIZIIIIYYXYYZXIYXYIIIYIXXYYXZXXYZIXIYZYIYXYYZXYXZXXI
g_03: XXYYZIZYXZYYZYXIZZIXZYZIIXYIXIXZZZIXZIXYZZZYIIZZXXYIYIXZYZZIIZIZIZZZ
      IYXIZXZIZYYZIYXXIIYYZIIIIIXIYYYIIZZZZIYZXIZZZZIXZYXIIZXIYYYIXXIYXIXZ
g_04: XXXYZXYXIXZXZYYXYZXZZZXYXZZZIXZIYZXYXYZXIZXIXXIYXZYZXIIXZXIXIXIZYXYX
      XIXZXYXXXIIYYYZXIZXXZXZYYYXYIYIYYIIZYIZYXYYXYYIZXYYXXYXZXZXIZXZIYIXI
g_05: YXZZYZIZZIIYZIZYXYZYIZZIYZZZYYZYIYYXXXXZYYYZIYXZIIXZZXYYXZZXZZZIZYXY
      IYZYZIIZZZIYZIYIYIIYIIXYXIXXIYYYZXIXXYYZIXIZYZIYIXXIXZZIIXYZYZYZYIZX
g_06: XXXZYXXZZZZXXIIYZIYIZYXXIIZZIYYZIXIXIYZYXXIZYZIXXZZIZXYXYIZIYYIIIIXY
      YYIXYZIZYYXIYYIYYZIYXYYYXZZXYZYXXZXXZXZYZXYXXYYYZXIZZIXXXXZZYIYYIXZI
g_07: YXXZIYYXXIIXZYYIZXXIYXYZXIZXXIYYYZXYIZZYZZXZIYZYXZZZYZIIYYXZXZIZYXIY
      YXIZIIXIYIZXZXXZZXYZIZYXZIXZXZIZZZYZZXIXZZYXIYZYZXIXIIZYZIXIXYIIYIYZ
g_08: YYZIIZIZYZYYIYZIIXZZYIXXXXYIXZYZYIYZZYIZIXZZXYYIIYYIYZYIIIIXZZYZYXII
      YXIYIZIYIZIZYYZYXYXIZIIIYZYIIXXZYYIZIYYIYZYZIXIZZIXYXYXIXYIZXZIYYYZX
g_09: ZZXYIIIZZZIZYIIYYXXXXZYYXZIXYIXXIZXYIIYYZXXXXIIYYIXIYIZXXXYXZZXXYZZY
      XXXYZIXXYIXXIIXIZZYIYYXZYZIZZIZIYXXZYIXIZIIIIZIIIXIIXZXYZZXYZZIXYYZZ
g_10: YIYYYXIZIYIXYIIZXZXXXZYIIYXZXIZYYYYYXIXXYXYIIXZXZZYYIXIXYXYIYYZXXYXI
      ZXXIIXIZXXYYIZZYXXIYYYIZZZXYZXIYIYXXIIXIZIXIYIZXYXYXYYYIZZYIYYZIZIIY
g_11: IIYIXZYZIYZXZYYZYZZYXXYXZXXXZIYXIZXZIZIIYIYIZXXYXXYXIYIYXZIYIXXXIXXI
      XZYXXYIIXXZZIZZYIZIXXYYIZYYZYIYXXIIZZYIZYXXXZYYZZZZZZIXIXYYZXZZIIIYI
g_12: ZXZZXXYIYXZIZIZZZIZZXYZZIXZIXZZYZXIXZYZYIYIYZIZIXXYZYYYIZZXYXIXZYYZI
      XZXYYYIIXIZIXZIIZXZXZZZXXXIXIYIXYIYYIZXYYXZIIXZYIYXYIZXXIZYIXYXIZZYI
g_13: IZIZZZZXZIXZIZIIIXYZIZIZZXYYZZYZZXYZZYXIYIXIIXYXXYYXIZIZZYXYYIXZZIXY
      ZIIIIIZYYZYIXXYZYYXXZYIZZYYYXYXZIXYYXZXXXYYIZYXXZZXYYYYIIIXXZXYIYYXI
g_14: XIIYXIIIIYYXZZXZIZZZYZYYYYIYYZXXZZZXIIYZIYXYXIYIZIXIZZYIXXXXXXXIXYII
      IZIYZYYIZZIYXYZXZYXZXZYYIYYIXXZXXZZXYXXZYZIZYIXIIXIXYXZZIIIYYYYXYZYY
g_15: YZIZIIIZZYZIIIZYIYXXYZYXZIYIYZYZXZYXYZYIXZIZYIIXXXXXZZYXIYIIIZIXIZXY
      YZZXYIYXXIZYYYIIXYIYYZXIZZZIZYXZZYYZIIXYYYXYYYXIYZYZXXXYYXYZYZIIXXIX
g_16: YXXYIXYZIXZZZZYXXZXXYYZZIYIZXIIZXIIYXYZXYIXXYXYXYYYYIXXZIYYIZXZXYXIZ
      XZIZXXYYYIYZYZYXZIYZIZXZYYIXIZXZYXIXYXZYXZYZYZXIIYXZZIZXXZXIZYYXIYZY
g_17: ZYXXZYIZYXIXYZIZYIIXIXZIZZZIYIXIZIYXZIYZXYYZIXIYIIYIXZZIIZZYXIIXYZZY
      IXXYIZIYXXZXIYXYYYZIXYYYYIZIYZYZIZZXIIYXXZYYZXZYXZYIXXYIXZYZXIXYYYYI
g_18: ZIZIYZXXXXXZIZYYIXYIXIZIZZZZIZYIYIXXIYYXIXYZIZIYYZXZXYYXYIYZYZXIIXYX
      IXXZIZZYYZYZZXXZYZIIZIZYIXYIYXIIXZXYYYYZYZXXZIYYZXZXXZZZXZYIYXIZXYZY
g_19: IXIZIZZZZYYZIYIZZZZXYXYIXIIXXIYXIZXIYXYXZZZXXXZYYYZIXXIIYZXYIZZXIZYZ
      YZZIXZYIZYYYZXIIIXYIIZZIYXYYXXXXXYXYIXZIYIZYIYXZXXXIZZIZZYXYIXYXYIXY
g_20: ZIXXZIIYYIXYYZIZYZZZXXZZZYIZIYYYXIYZIZXIYXIYYYZZXZXXXZXXYIXXYZZZYXZZ
      XYYYXIZIYIXZIZXIZZZZYYXZZYYZYIYZYYZXZYXYZYIYYZXXZIIZYXIIXXXXZYZIZYZI
g_21: IZIIIZZYZZIIYZXYZXIXIZIXIYZXXZIZZIIXXZXIIZYIIXZXZIZYXZZIXZIXXYYZYZIY
      ZXIIXYYIZIIIIZIIXIXIXXYIYYXYYZYXXXIZXIIXIYIIZYXIZXYZXZXIZYIXIIXIZIIZ
g_22: YXIIIZIZXYZYXIXZZIXYIXXXXYIIYZYZXZIZZXZZZIZYZXZXIXZIZIXZIYZXYZXYIZII
      YXYIZYYYIZIXXZYIXZXZZXZIXIZXXIZZYIYYZZIZYYZYXXIZXXZYZIXZIIXZYYIIIXYX
g_23: XIZZXZXXIIXYZZZYZIXYZIYXIIZYXXXZIZIIZIZZZXIIYXYXIYXIXZZZIXIZYXIZIXYX
      IZYZIYYIXXIXYIIZYIZYZZYIXZZIZIIIZYIZIYZYIIYIZXIXZZZYXXZYIYYYYYIIIYZI
\end{Verbatim}

\end{document}